\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{tikz,xcolor}
\usetikzlibrary{positioning,arrows.meta}
\definecolor{ink}{HTML}{153F53}
\definecolor{sea}{HTML}{006D70}
\definecolor{rust}{HTML}{AC4922}
\usepackage[colorlinks,linkcolor=ink,citecolor=sea,urlcolor=sea]{hyperref}
\usepackage{bookmark}
\usepackage{needspace}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\hypersetup{pdftitle={Keeping Colours Frequent with Finite Memory},pdfauthor={Saman Farhat}}
\newcommand{\val}{\operatorname{val}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\HH}{\mathcal H}
\newcommand{\FF}{\mathcal F}
\newcommand{\one}{\mathbf 1}

\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage{unified-manuscript}
\AtBeginDocument{\setlength{\headwidth}{\textwidth}}
\renewcommand{\sfManuscriptRunningTitle}{Keeping Colours Frequent with Finite Memory}
\renewcommand{\sfDisclosureText}{AI tools assisted in preparing this manuscript. The author takes responsibility for its content.}
\AtBeginDocument{\hypersetup{pdftitle={Keeping Colours Frequent with Finite Memory},pdfauthor={Saman Farhat}}}
\begin{document}
\sfManuscriptTitle{Keeping Colours Frequent with Finite Memory}{Saman Farhat}

\begin{abstract}
In each round a presenter offers $a\ge2$ distinct colours, including
the current one, and the selector's choice becomes current. A
colour's upper frequency is the limit superior of its share of the
choices. The score is the $a$th largest upper frequency. For finitely
many colours connected by overlapping offers, we show that the
supremum $V$ of scores guaranteed by deterministic selectors with
finite memory equals the value of a one-round game. The selector
chooses a distribution on each offer, and the presenter forms any
mixture of these distributions. Its $a$th largest entry gives the
score. For $(a-1)$-sets $I,J$ contained in offers, let $Q_{I,J}$
count the offers containing both. We prove $V\le1/\rho$, where
$\rho$ is the largest eigenvalue of $Q$, and characterize equality.
The bound is exact for any partition into groups of arbitrary
sizes if the offers are precisely the sets of $a$ colours from
$a$ distinct groups. For pairs these are the only equality cases.
Whenever the bound is exact, a finite selector attains $V$ if and
only if $\rho$ is an integer.
\end{abstract}

\section{How often can two colours be chosen?}

Suppose the current colour is $3$ and we are offered the pair
$\{1,3\}$. If we want two colours to occur often, why choose $3$
again?

Start with any one of four colours. In each round a presenter
offers a pair containing the current colour. A selector chooses
one member of the pair, which becomes current. The presenter can
repeat the first pair forever, so we cannot count on seeing a
third colour. We ask how large a share of the rounds we can secure
for each of two colours. For now, take a colour's share to be the
limit superior of its frequency in the first $t$ rounds as $t$
tends to infinity.

Consider the rule that always changes colour. No colour occurs
twice in succession. Take a subsequence of times along which all
four frequencies converge. The largest limit is at most $1/2$,
so the other three sum to at least $1/2$ and one of them is at
least $1/6$. Thus two colours have shares of at least $1/6$.
To see that the estimate is sharp for this rule, start at $1$.
Let the presenter offer $\{1,2\}$ twice, then $\{1,3\}$ twice,
then $\{1,4\}$ twice, and repeat. The choices run in the cycle
\[
                         2,1,3,1,4,1 .
\]
From any other start, the presenter can first pair the current
colour with $1$. When all pairs are legal, no selector with finite memory can
improve on $1/6$.

Now forbid just $\{3,4\}$. The same six choices are still possible,
so the rule gains nothing. But every time $3$ or $4$ is offered,
its partner must be $1$ or $2$. We can afford to favour $3$ and
$4$ on these pairs, even if this sometimes means choosing the
current colour again. The optimal fraction of replies
to $\{1,3\}$ that choose $3$, for example, is $(\sqrt5-1)/2$.
Section~\ref{examples} shows how this irrational proportion leads
to the value $1/(3+\sqrt5)$. Finite rules can approach this value
arbitrarily closely, but none attains it (Figure~\ref{pairsfig}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1.3cm,y=1.3cm,every node/.style={font=\small}]
\foreach \dx/\d/\name/\v in {0/1/All pairs/{1/6},6/0/One missing pair/{1/(3+\sqrt5)}}{
  \begin{scope}[xshift=\dx cm]
  \coordinate (a) at (-1,0);
  \coordinate (b) at (1,0);
  \coordinate (c) at (0,.78);
  \coordinate (d) at (0,-.78);
  \draw[ink,line width=.9pt] (a)--(c)--(b)--(d)--cycle (a)--(b);
  \ifnum\d=1 \draw[sea,line width=1.3pt] (c)--(d);\fi
  \foreach \k/\l in {a/1,b/2,c/3,d/4}{
   \node[circle,fill=white,draw=ink,line width=.8pt,inner sep=1.7pt] at (\k) {\l};
  }
  \node[ink] at (0,-1.45) {\name\quad $\v$};
  \end{scope}}
\end{tikzpicture}
\caption{Each edge is a legal pair. With all six pairs, always
changing colour attains the best guarantee for two colours. Removing
$\{3,4\}$ raises the supremum from about $0.167$ to $0.191$.
The rule that always changes colour still guarantees only $1/6$.}
\label{pairsfig}
\end{figure}

\Needspace{9\baselineskip}
\subsection{Rules and score}\label{rules}

Let $U$ be a set of $N$ colours and fix $2\le a\le N$.
The legal \emph{offers} form a family $\HH$ of $a$-element subsets
of $U$. Every colour occurs in some offer. We assume that $\HH$
is \emph{connected}, meaning that we can get from any colour to
any other in steps between colours that occur together in an offer.

The initial colour is supplied and does not count as a choice.
In round $t$ the presenter names an offer $S\in\HH$ containing
the current colour. The selector chooses $x_t\in S$. We record
$x_t$ and make it current. Choosing the current colour again is
a \emph{hold}.

Both players see the public history and use deterministic strategies.
A \emph{finite selector} has a finite set of private memory states,
an initial state and fixed rules for choosing a colour and updating
the state. These rules take as inputs the state, the current colour
and the offer. There is no external clock. The presenter has
unrestricted memory and may know the selector's rules and reconstruct
its state.

For a play $x_1,x_2,\ldots$, the \emph{prefix frequency} of colour
$i$ at time $t$ and its \emph{upper frequency} are, respectively,
\[
 f_i(t)=\frac{|\{s:1\le s\le t,\ x_s=i\}|}{t},
 \qquad \ell_i=\limsup_{t\to\infty} f_i(t).
\]
Write $f(t)=(f_i(t))_{i\in U}$ and $\ell=(\ell_i)_{i\in U}$.
For a real vector $z$ on $U$, let $g(z)$ be its $a$th largest
entry, counting ties. The \emph{score} of the play is $g(\ell)$.
Thus a score of at least $b$ means that at least $a$ colours have
upper frequency at least $b$. Which colours qualify can depend
on the play. Even on one play, their upper frequencies can be
realized along different subsequences.

For a fixed initial colour define the \emph{finite-memory value}
by
\[
 V=\val(\HH)=\sup_{\text{finite selectors}}\,
                 \inf_{\text{presenters}} g(\ell).
\]
A selector \emph{attains} $V$ if it guarantees $g(\ell)\ge V$.
It \emph{wins at threshold $b$} if it guarantees $g(\ell)>b$.
These conditions differ at $b=V$. Theorem~\ref{character} shows
that the thresholds at which a finite selector can win are precisely
those below $V$, whether or not $V$ is attained.

\subsection{Main results}

A selector that remembers the whole history can give at least $a$
colours upper frequency one (Proposition~\ref{history}). Each of
these colours in turn accounts for almost all the choices so far.
Against a finite selector the presenter can force all the frequencies
to converge, with score at most $V$.

Theorem~\ref{character} explains why the proportions in the
four-colour example matter. Suppose we prescribe, for each offer,
what fraction of the replies should go to each of its members.
To evaluate this prescription we may allow the presenter to mix
the offers in \emph{any} proportions, even though the next offer
must contain the current colour. Optimizing the prescription gives
$V$. A finite selector attains $V$ exactly when some optimal
prescription uses only rational numbers.

Our main result concerns colours partitioned into groups of
arbitrary sizes. An offer takes one colour from each of $a$
distinct groups and every such choice is allowed. The missing
pair in Figure~\ref{pairsfig} corresponds to the three groups
$\{1\},\{2\},\{3,4\}$. To compute $V$, start with a set of $a-1$
group labels. Add a missing label in as many ways as there are
colours in its group, then remove any label, possibly the one
just added. The matrix in Section~\ref{groupssec} counts the ways
to pass from each starting set to each possible final set.

Theorem~\ref{groups} gives $V$ as the reciprocal of the largest
eigenvalue of this matrix. A finite selector attains $V$ exactly
when the eigenvalue is an integer. The theorem also gives the
unique optimal proportions for replying to each offer, though
different rules can realize the same proportions. When all
$a$-subsets are legal, a particularly short rule attains the value
$1/[a(N-a+1)]$. We need only remember the last $a-1$ choices and
avoid them
(Section~\ref{short}).

For general $\HH$, consider the offers that share a fixed set of
$a-1$ colours. If we set those colours aside, each of these offers
has just one member left. By balancing the shares of the remaining
members we obtain an upper bound in terms of a largest eigenvalue
(Theorem~\ref{upper}). Theorem~\ref{criterion} tests whether
including other offers can lower the bound. For pairs, equality
holds exactly when the graph of legal pairs is \emph{complete
multipartite}, meaning that some partition allows precisely the
pairs between distinct groups (Corollary~\ref{pairclass}). For
triples, Example~\ref{twotriangles} shows why one must compare
the sizes of the shares as well as which replacements are legal.

Sometimes we must first determine which offers the presenter can
make. In Section~\ref{trees} a colour is a spanning tree, a choice
of edges connecting all vertices of a graph without a cycle. The
presenter blocks edges before the selector replies. For two blockers
on the complete graph with four vertices, twelve offers govern
infinite play. We find the exact worst score of an eight-state rule
and give bounds on the optimal score.

\subsection{Related work}

Bianco et al.~\cite[Section~3]{fairness} study games on coloured
graphs in which all colour frequencies must converge, either to
equal shares or to a prescribed vector. In a mean-payoff game
each move contributes a vector of rewards and one considers
their long-run averages. In the finite-memory threshold problem
of Chatterjee et al.~\cite[Section~2]{cdhr}, both players use finite
memory and every coordinate must meet its prescribed threshold.

Here a choice of $i$ contributes one to coordinate $i$ and zero
to the others. Taking the upper limit of each average and allowing
the successful colours to depend on the play gives
\[
 g(\ell)=\max_{\substack{S\subseteq U\\|S|=a}}\ \min_{i\in S}\ell_i .
\]
The maximum ranges over all $a$-sets, including those that are never
offered. This combination of minima and maxima of upper averages
is a \emph{mean-payoff expression} in the sense of
Velner~\cite[full version, Section~5.1]{velner}. For each cycle
one can average the rewards along its edges. Velner uses the
convex hull of these cycle averages, the set of all their weighted
averages, to study finite strategies. He also notes that an optimal
finite strategy need not exist~\cite[full version, Sections~1 and~3]{velner}.

In repeated games, \emph{approachability} asks whether a player can
keep the average reward vector arbitrarily close to a target set
from some time onward with arbitrarily high probability.
Lehrer and Solan~\cite[Definition~2 and Theorem~1]{lehrer}
show that a closed target is approachable with bounded
memory exactly when it contains an approachable convex set. The
memory bound may depend on the desired accuracy. In their game
the players act simultaneously. Here the selector sees the offer
before replying, and the reply restricts the next offer.

Our argument for a fixed selector builds on the project
notes~\cite{damp08}. The case of all pairs and the application to graphs with
several edges joining the same two vertices draw on~\cite{damp09}. We give
the proofs here. The presenter can always repeat the last offer.
Against a finite selector this eventually produces a cycle of
replies. Why should one such cycle per offer suffice to determine
the value?

\section{One distribution per offer}

Suppose we answer successive occurrences of $\{1,3\}$ with
$3,3,1,3,3,1,\ldots$, keeping our place in the list whenever
another offer intervenes. Among the replies to this pair, the
share of $3$ tends to $2/3$ if the pair occurs infinitely often.
Even if it occurs only a few times, the number of replies equal to
$3$ differs from two thirds of the number of occurrences by less
than one. It is this bound on the error that lets us use a separate
list for each offer.

For each $S\in\HH$, let $p_S$ be a \emph{distribution} on $U$,
a vector of nonnegative entries summing to one and vanishing outside
$S$. We interpret $p_S(i)$ as the intended proportion of replies
to $S$ that choose $i$. We call the family $p=(p_S)_{S\in\HH}$
\emph{rational} if all its entries are rational. Such proportions
can be prescribed by deterministic lists.

For proposed offer proportions $\lambda_S\ge0$ with
$\sum_S\lambda_S=1$, the predicted colour frequencies form the
\emph{mixture} $\sum_S\lambda_S p_S$.
The set of all mixtures is the convex hull of the $p_S$. Put
\[
 F(p)=\min\{g(z):z\in\conv\{p_S:S\in\HH\}\}.
\]
This minimum allows every choice of coefficients. The restriction
on consecutive offers enters only in the proof.

\begin{theorem}\label{character}
For any initial colour,
\[
                       V=\max_p F(p).
\]
There exists a finite selector winning at threshold $b$ if and
only if $b<V$. Against every finite selector some play has convergent
frequencies and score at most $V$. A finite selector attaining $V$
exists if and only if some maximizing family is rational.
\end{theorem}

The assertion about convergent frequencies matters at the endpoint.
An infimum equal to $V$ would by itself leave open the possibility
that every play scores strictly more than $V$.

\begin{proof}
\emph{From lists to a guarantee.}
Fix a rational family $p$. For each $S$ clear the denominators in
$p_S$ to make a cyclic list with the prescribed proportions. Keep
one counter per list. On seeing $S$, choose the next entry on its
list and advance only its counter. If $n_S(t)$ counts the occurrences
of $S$ in the first $t$ rounds, then
\[
                t f(t)=\sum_S n_S(t)p_S+O(1)
\]
in each coordinate. A complete turn through a list gives precisely
the prescribed counts. The unfinished parts have total length at
most the sum of the list lengths, independently of $t$.

Divide by $t$. The coefficients $n_S(t)/t$ sum to one, so every
limit point of $f(t)$ lies in the closed convex hull of the $p_S$.
Choose one such point $z$, which exists since the frequency vectors
lie in a compact set. Along the corresponding subsequence every
coordinate converges, and $\ell_i\ge z_i$ for each $i$. Increasing
coordinates cannot decrease the $a$th largest entry. Hence
$g(\ell)\ge g(z)\ge F(p)$, even if the upper frequencies are reached
along different subsequences.

\emph{Allowing real proportions.}
Changing every entry of $p$ by at most $\eta$ changes each coordinate
of a mixture with fixed coefficients by at most $\eta$. Its $a$th
largest entry changes by at most $\eta$ as well. Taking the minimum
over the same coefficients in both families preserves this bound.
Thus $F$ is continuous. The set of families is a finite product of
closed, bounded sets, so $F$ has a maximum $W$. Approximating a
maximizer by rational families gives $V\ge W$ and a strict win at
every $b<W$.

We shall use the fact that $W>0$. Give each member of each offer
mass $1/a$. No coordinate of a mixture exceeds $1/a$. Deleting
the $a-1$ largest coordinates leaves at least $1/a$ in total on
$N-a+1$ colours, so the largest remaining coordinate is at least
$1/[a(N-a+1)]$.

\emph{From an arbitrary finite selector to cycles.}
Fix the selector. Make a directed graph whose vertices are the
reachable pairs of current colour and private memory state. From
each vertex draw one edge for each legal offer, leading to the pair
after the reply. We can choose a nonempty set $K$ of vertices in
which any vertex can reach any other and from which no edge leads
out. Indeed, grouping mutually reachable vertices gives a finite
acyclic graph of components. Take a component with no outgoing
edge. Such a $K$ is called a \emph{bottom strongly connected
component}.

If some colour is absent from $K$, connectivity of $\HH$ gives an
offer containing both a represented and an absent colour. Reach a
vertex in $K$ at which that offer is legal and repeat it forever.
Every reply stays in $K$, so at most $a-1$ colours occur from then
on. The sequence eventually repeats periodically, giving convergent
frequencies and score zero.

Otherwise every colour occurs in $K$. For each $S$, start at a
vertex of $K$ with current colour in $S$ and repeat $S$. This
remains legal after every reply. The selector is deterministic and
$K$ is finite, so the resulting walk eventually follows a cycle.
Choose one such cycle for each $S$, write $L_S$ for its length and
let $p_S(i)$ be the fraction of its replies equal to $i$. This gives
a rational family. Having chosen all the cycles in the same $K$,
we can travel from any one of them to any other.

\emph{Realizing a mixture on one play.}
Fix $z=\sum_S\lambda_Sp_S$. Choose a base vertex on each cycle
and paths in $K$ that visit these vertices in order and return to
the first. Reach the first base from the initial position. In batch
$j$, follow the paths once, going round the cycle for $S$ exactly
$\lfloor j\lambda_S/L_S\rfloor$ times at its base.

Rounding costs less than one turn per cycle and the paths have fixed
total length. Batch $j$ therefore has length $j+O(1)$ and count
vector $jz+O(1)$. After $J$ batches the elapsed time is
$J(J+1)/2+O(J)$, including the initial path. The discrepancy between
the count vector and $t z$ is $O(J)$ at these times. It is still
$O(J)$ anywhere in the next batch, since that batch has only $O(J)$
rounds. Thus $f(t)\to z$ along all prefixes. The presenter can
follow this plan by reconstructing the selector's state.

A minimizing mixture gives a play of score $F(p)\le W$. Together
with the zero-score case this proves $V\le W$ and excludes a strict
win at $V$. If the selector attains $V=W>0$, the zero-score case
cannot arise and its rational family must satisfy $F(p)=V$.
Conversely, the lists for any rational maximizer attain $V$.
\end{proof}

\paragraph{Computing a guarantee.}
To find the $a$th largest entry we may discard $a-1$ entries and
ask how small the largest remaining one can be. Discarding the
$a-1$ largest is optimal, even in the presence of ties. Thus
\begin{equation}\label{delete}
 g(z)=\min_{I\subset U,\ |I|=a-1}\ \max_{i\notin I} z_i .
\end{equation}
We shall call $I$ a \emph{deletion}. For a fixed family $p$ we can
minimize over deletions first and mixtures second. For each $I$
minimize $h$ subject to
\[
 \lambda_S\ge0,\qquad \sum_S\lambda_S=1,\qquad
 \sum_S\lambda_S p_S(i)\le h \quad(i\notin I).
\]
The least of these linear program values is $F(p)$. For rational
$p$ each program has rational data and a finite optimum, hence a
rational optimal value. In particular, a finite selector cannot
attain an irrational $V$. The programs evaluate a given $p$.
Finding a maximizing $p$ is a separate problem.

\paragraph{Approximating the value.}
Fix an integer $m\ge1$. In each offer of a maximizing family, round
the numbers $m p_S(i)$ down and give one extra unit to each of the
entries in $S$ with the largest fractional parts until the sum is
$m$. Dividing by $m$ changes every proportion by at most $1/m$.
The continuity estimate in the proof now gives a guarantee of
$V-1/m$ with one list of length $m$ per offer. The counters together
use at most $m^{|\HH|}$ private states.

\section{When is the spectral bound exact?}\label{sec:spectral}

There is a particularly simple way to use a deletion. Fix $a-1$
colours and mix only offers containing all of them. Once we delete
those colours, each offer contributes to just one coordinate. The
presenter can therefore choose the coefficients to make all these
remaining contributions equal. We first ask how well the selector
can do against mixtures of this kind.

Call an $(a-1)$-set contained in an offer a \emph{face}, and write
$\FF$ for the family of faces. We abbreviate $S\setminus\{i\}$ to
$S-i$ and $I\cup\{j\}$ to $I+j$. The colours that complete $I$ to
an offer are its \emph{extensions},
\[
                 E(I)=\{j\notin I:I+j\in\HH\}.
\]
To keep track of all the faces at once, let $R$ be the matrix with
one row per face and one column per offer, and put
\[
 R_{I,S}=\begin{cases}1& I\subset S,\\0&\text{otherwise},\end{cases}
 \qquad Q=RR^{\mathsf T}.
\]
Thus $Q_{I,J}$ counts the offers containing both $I$ and $J$.
For pairs, the diagonal records the degrees of the colours and
the off-diagonal entries record adjacency. In general, the offers
and all their subsets form a \emph{simplicial complex}. In the
terminology for such complexes, $Q$ is the unweighted \emph{up
signless Laplacian} in dimension $a-2$, where a set of size $a-1$
has dimension $a-2$~\cite[preprint, Section~2.2]{fan}.
We use only the counting interpretation of $Q$. Write $\rho(Q)$
for its largest eigenvalue.

\begin{theorem}\label{upper}
Every connected family satisfies $V\le 1/\rho(Q)$. If $Q$ has a
positive eigenvector $w$ for $\rho(Q)$ and equality holds, the unique
maximizing family is given by
\begin{equation}\label{forced}
            p_S(i)=\frac{w_{S-i}}{\sum_{k\in S} w_{S-k}}
                    \qquad(i\in S).
\end{equation}
\end{theorem}

\begin{proof}
Fix $p$. If $p_S(i)=0$ for some $i\in S$, the mixture consisting
of $p_S$ alone has fewer than $a$ positive coordinates and $F(p)=0$.
Otherwise, for each face $I$ put
\[
                 H_I=\sum_{j\in E(I)}\frac{1}{p_{I+j}(j)} .
\]
To leave the same mass on each $j\in E(I)$ after deleting $I$,
give $I+j$ coefficient $1/(H_I p_{I+j}(j))$. These coefficients
sum to one. Each extension now has mass $1/H_I$, and all other
colours outside $I$ have mass zero. By~\eqref{delete},
$F(p)\le1/\max_I H_I$.

We need a lower bound on $\max_I H_I$ independent of $p$.
Since $Q$ is nonnegative, the Perron--Frobenius theorem gives a
nonnegative unit eigenvector $w$ for $\rho(Q)$. Average the $H_I$
with weights $w_I^2$, then collect the terms belonging to each
offer. Cauchy--Schwarz gives
\begin{align*}
 \max_I H_I
 &\ \ge\ \sum_I w_I^2 H_I
 = \sum_S\sum_{i\in S}\frac{w_{S-i}^2}{p_S(i)}\\
 &\ \ge\ \sum_S\Big(\sum_{i\in S} w_{S-i}\Big)^2
 = w^{\mathsf T}Qw=\rho(Q).
\end{align*}
Indeed, within $S$ the two vectors in Cauchy--Schwarz have entries
$w_{S-i}/\sqrt{p_S(i)}$ and $\sqrt{p_S(i)}$, and the latter has
squared norm one. Theorem~\ref{character} gives the bound on $V$.
If $w$ is positive and $F(p)=1/\rho(Q)$, equality must hold for
each $S$ separately. The two vectors are then proportional, which
gives~\eqref{forced} after normalization.
\end{proof}

\subsection{Testing all offers against one face}

The bound used only offers containing a common face. We must now
decide whether the presenter gains by bringing in other offers.
First form the \emph{face graph}, with vertex set $\FF$ and an edge
between two distinct faces whenever an offer contains both. Even
when $\HH$ is connected, its face graph can be disconnected. For
instance, two triples meeting in just one colour have no pair in
common.

When the face graph is connected, the positive off-diagonal entries
of $Q$ connect all its indices. By Perron--Frobenius there is a
positive eigenvector $w$ for $\rho(Q)$, unique up to scaling. Use
it to define $p$ by~\eqref{forced}. For a fixed face $I$ give each
colour $j$ the weight
\begin{equation}\label{weight}
 c^I_j=\begin{cases}
       1/p_{I+j}(j) & j\in E(I),\\
       0 & \text{otherwise}.
     \end{cases}
\end{equation}
On $I+j$ only $j$ has positive weight, and its weight times its
share is one. Thus the mean weight of a reply is one on every
offer containing $I$. It remains to compare this mean with the
mean on each other offer.

\begin{theorem}[Equality test]\label{criterion}
The value is $1/\rho(Q)$ if and only if the face graph is connected
and the family in~\eqref{forced} satisfies
\begin{equation}\label{test}
              \sum_{j\in S} c^I_j p_S(j)\ \ge\ 1
              \qquad (I\in\FF,\ S\in\HH).
\end{equation}
\end{theorem}

\begin{proof}
Write $\rho=\rho(Q)$. Suppose first that $V=1/\rho$ and choose a
maximizing family $p$. Its entries on each offer are positive. Let
$w$ be a nonnegative unit eigenvector for $\rho$. We do not yet
know whether it is positive everywhere. All the inequalities in
the proof of Theorem~\ref{upper} are equalities. In particular, the
weighted average of the $H_I$ equals their maximum, so
\[
                H_I=\rho\qquad\text{whenever } w_I>0 .
\]
For these faces define $c^I$ by~\eqref{weight} using the maximizing
family $p$.

\emph{If a test fails.}
Fix such an $I$. Suppose an offer $S$ has mean weight
$d=\sum_{j\in S}c^I_j p_S(j)<1$. Then $S$ does not contain $I$.
Give $S$ a small coefficient $\epsilon>0$. It already contributes
$\epsilon p_S(j)$ to each extension $j$, so to bring all extensions
up to a common mass $h$ we need only supply the difference. Take
\[
 h=\frac{1-\epsilon+\epsilon d}{\rho},\qquad
 \lambda_{I+j}=c^I_j\bigl(h-\epsilon p_S(j)\bigr)
                 \quad (j\in E(I)).
\]
For small enough $\epsilon$ we have $h>\epsilon$, so all these
coefficients are positive. They sum to $h\rho-\epsilon d=1-\epsilon$.
Every colour outside $I$ that is not an extension receives at most
$\epsilon$, all of it from $S$. Deleting $I$ therefore gives
$F(p)\le h<1/\rho$, a contradiction.

\emph{Reaching every face.}
We have proved that every offer $S$ meets $E(I)$ whenever $w_I>0$.
Also, if $w_I>0$ and $J$ is adjacent to $I$, then
$\rho w_J=(Qw)_J\ge Q_{J,I}w_I>0$. Start with an offer $T$ containing
a face of positive weight. All its faces lie in the same component
and have positive weight. To reach a given $S\ne T$, choose
$i\in T\setminus S$ and put $I=T-i$. Take $j\in S\cap E(I)$.
The offer $I+j$ shares $I$ with $T$ and has one more colour in
common with $S$. All its faces are still in our component. Repeating
this step reaches $S$. Every face is thus in the same component and
$w$ is positive throughout. Theorem~\ref{upper} now forces
\eqref{forced}, and we have already proved the tests for this family.

\emph{From the tests to all deletions.}
Conversely, suppose the face graph is connected and the tests hold.
For $p$ given by~\eqref{forced}, summing the weights of the extensions
of $I$ gives
\[
              \sum_j c^I_j=\frac{(Qw)_I}{w_I}=\rho .
\]
Consider an arbitrary deletion $J$. It need not be a face. We need
a weight vector that vanishes on $J$. Choose a face $I$ maximizing
$|I\cap J|$. If some $j\in J$ extended $I$, we would have
$j\notin I$ and, since $|I|=|J|$, some $i\in I\setminus J$.
The face $(I-i)+j$ of $I+j$ would meet $J$ in one more colour.
Hence $E(I)\cap J$ is empty, as required. Averaging~\eqref{test}
over the offers in any mixture $z$ now gives
\[
           1\ \le\ \sum_j c^I_j z_j
             \ \le\ \rho\max_{j\notin J} z_j .
\]
Since this holds for every $J$, equation~\eqref{delete} gives
$F(p)\ge1/\rho$. The reverse bound is Theorem~\ref{upper}.
\end{proof}

\begin{corollary}\label{integral}
Whenever the spectral bound is exact, a finite selector attains the
value if and only if $\rho(Q)$ is an integer.
\end{corollary}

\begin{proof}
If a finite selector attains the value, Theorem~\ref{character}
and the linear programs following it give $V\in\mathbb Q$. By
exactness, $\rho(Q)=1/V$ is rational. The characteristic polynomial
of $Q$ is monic with integer coefficients, so any rational root is
an integer.

Conversely, suppose $\rho(Q)$ is an integer. By
Theorem~\ref{criterion} the face graph is connected, so the
eigenspace for $\rho(Q)$ is one-dimensional and contains a positive
vector. Row reduction of $Q-\rho(Q)\mathrm{Id}$ over the rationals
gives a rational vector spanning this space. Choose its sign to
make it positive. Formula~\eqref{forced} then gives a rational
maximizer, and cyclic lists attain the value.
\end{proof}

\subsection{What ordinary exchange misses}\label{six}

Ignore the sizes of the positive weights in~\eqref{test} for a
moment. Since only extensions have positive weight, each offer $S$
must meet $E(I)$ for every face $I$. This condition has a familiar
form. Given two offers $T,S$ and any $i\in T\setminus S$, we can
replace $i$ in $T$ by some $j\in S\setminus T$ and still have an
offer. Indeed, apply the condition to $I=T-i$. Conversely, write
$T=I+i$. If $i\in S$, the offer $S$ already meets $E(I)$. Otherwise
the replacement supplies a member of $S\cap E(I)$.

This rule is the \emph{basis exchange axiom}. One can define a
\emph{matroid} by specifying a nonempty family of sets, called its
\emph{bases}, satisfying this axiom. Its independent sets are
the subsets of the bases~\cite[Theorem~1.2.3 and Corollary~1.2.5]{oxley}.
We shall use only the exchange axiom.

For pairs, exchange suffices for equality
(Corollary~\ref{pairclass}). To see what can go wrong for triples,
suppose two faces $I,J$ have the same extensions. If the bound is
exact, then for every $j\in E(I)=E(J)$ we must have
\begin{equation}\label{same}
                       p_{I+j}(j)=p_{J+j}(j).
\end{equation}
Indeed, $J$ contains none of its own extensions. Thus $j$ is the
only colour in $J+j$ of positive weight under $c^I$, and the test
gives $p_{J+j}(j)/p_{I+j}(j)\ge1$. Interchanging $I,J$ gives the
reverse inequality.

\begin{example}[Exchange without equality]\label{twotriangles}
On six colours allow every triple except $123$ and $145$, writing
$ijk$ for $\{i,j,k\}$. These offers satisfy basis exchange, but
$V<1/\rho(Q)$.
\end{example}

\begin{proof}
Every pair is a face. Since the forbidden triples share only one
colour, at most one of the four colours outside a pair fails to
extend it. A triple avoiding all the extensions would have to be
the pair together with that exceptional colour, hence forbidden.
This proves exchange. The successive replacements in the proof of
Theorem~\ref{criterion} also show that the face graph is connected.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[every node/.style={font=\small},
  pt/.style={circle,fill=white,draw=ink,minimum size=5.6mm,inner sep=0pt}]
\coordinate (a) at (0,0);
\coordinate (b) at (-1.55,.9);
\coordinate (c) at (-1.55,-.9);
\coordinate (d) at (1.55,.9);
\coordinate (e) at (1.55,-.9);
\draw[fill=rust!9,draw=rust,thick] (a)--(b)--(c)--cycle (a)--(d)--(e)--cycle;
\foreach \v/\i in {a/1,b/2,c/3,d/4,e/5} \node[pt] at (\v) {$\i$};
\node[pt] at (2.65,0) {$6$};
\node[anchor=west] at (4,.65) {Face};
\node[anchor=west] at (5.8,.65) {Allowed extensions};
\draw[ink!60] (4,.36)--(9.15,.36);
\foreach \h/\s in {0/12,-.66/23}{
  \node at (4.48,\h) {$\s$};
  \foreach \x/\i in {6.3/4,7.4/5,8.5/6}
       \node[pt,fill=sea!9,draw=sea] at (\x,\h) {$\i$};}
\end{tikzpicture}
\caption{The shaded triangles mark the forbidden triples $123$ and
$145$. The pairs $12$ and $23$ have the same extensions. For
example, equality would force colour $4$ to have the same share in
$124$ as in $234$.}
\label{fig:triple}
\end{figure}

We compare the shares forced by~\eqref{forced} on the two rows of
Figure~\ref{fig:triple}. Put $\rho=\rho(Q)$ and let $w>0$ be a
corresponding eigenvector. Write $w_{ij}$ for its entry at the pair
$ij$, put $d_i=\sum_{j\ne i}w_{ij}$ and let $D_0=\sum_i d_i$.
A symmetry interchanging $123$ and $145$ fixes the normalized
positive eigenvector. The three pair entries on either forbidden
triple therefore have the same positive sum $C$. Let $\delta_{ij}$
be one if $ij$ lies in a forbidden triple and zero otherwise,
and let $m_i$ count the forbidden triples through $i$.

With all triples allowed, the four triples through $ij$ would
contribute $4w_{ij}+(d_i-w_{ij})+(d_j-w_{ij})$ to $(Qw)_{ij}$.
Subtract $C$ if a triple is missing. Summing the resulting equation
over $j\ne i$ counts each forbidden triple through $i$ twice. We get
\begin{align}
             (\rho-2)w_{ij}&=d_i+d_j-C\delta_{ij},\label{pairdiff}\\
             (\rho-6)d_i&=D_0-2Cm_i .\label{vertexdiff}
\end{align}
There are $15$ faces and $18$ offers, each with three faces. Testing
the largest eigenvalue against the all-ones vector gives
$\rho\ge\one^{\mathsf T}Q\one/15=18\cdot3^2/15>6$.
Now $m_1=2$, $m_2=\cdots=m_5=1$ and $m_6=0$. By~\eqref{vertexdiff},
$d_2=d_3=d_4=d_5$ and $d_1,d_2,d_6$ form a strictly increasing
arithmetic progression. Put
\[
       x=w_{12},\qquad y=w_{23},\qquad z=w_{24},\qquad r=w_{26}.
\]
Since $d_1+d_6=2d_2$, equation~\eqref{pairdiff} gives $w_{16}=z$.
The differences $y-x$ and $r-z$ both equal
$(d_2-d_1)/(\rho-2)$, while $z-y=C/(\rho-2)$. In particular,
$0<x<y<z<r$.

Suppose the bound is exact. The common extensions of $12$ and $23$
are $4,5,6$. Apply~\eqref{same} first to $4$, then to $6$. Using
\eqref{forced} and the symmetries of the forbidden triples gives
\[
       \frac{x}{2x+z}=\frac{y}{y+2z},
       \qquad
       \frac{x}{x+z+r}=\frac{y}{y+2r}.
\]
These equalities give $(2x-y)z=xy$ and $(2x-y)r=yz$, hence
$xr=z^2$. It follows that $r-z=(z/x)(z-x)>z-x$, contradicting
$r-z=y-x<z-x$.
\end{proof}

\section{Groups of arbitrary sizes}\label{groupssec}

Partition $U$ into $t\ge a$ nonempty groups of sizes
$n_1,\ldots,n_t$. A \emph{grouped offer} takes one colour from
each of $a$ distinct groups. We allow all such offers and no others.
Two colours in different groups can occur together, so $\HH$ is
connected. We can also pass between any two offers by changing one
colour at a time. First replace unwanted group labels by missing
ones, then change the colours within the groups. Consecutive offers
share a face, so the face graph is connected.

Faces with the same group labels have the same choices of extension.
This lets us compute the eigenvector using only the group sizes.
Write $[t]=\{1,\ldots,t\}$. Throughout this section $A$ ranges over
the $(a-1)$-subsets of $[t]$ and $B$ over the $a$-subsets. We use
$B-j$ and $A+j$ for removing and adding a group label. Starting
with a vector $y$ on the smaller sets, sum its entries over the
faces of each larger set to get a vector $u=Ly$. To go back, sum
over extensions, counting one choice for each colour in the added
group. Denote this second map by $D$ and their composition by $M$.
Thus
\begin{equation}\label{maps}
 u_B=(Ly)_B=\sum_{j\in B} y_{B-j},\qquad
 (Du)_A=\sum_{j\notin A} n_j u_{A+j},\qquad M=DL .
\end{equation}
To read row $A$ of $M$, add a missing label $j$ in $n_j$ ways and
remove any label, possibly $j$ itself. Every single replacement is
possible, and every diagonal entry is positive. We can therefore
get from any index set to any other in a common number of steps,
using diagonal steps to make up the difference. Some power of $M$
has all entries positive. By Perron--Frobenius the largest eigenvalue
$\rho$ of $M$, called its \emph{Perron root}, has a positive eigenvector
$y$. Fix such a $y$ and put $u=Ly$.

\begin{theorem}\label{groups}
For grouped offers the finite-memory value is $1/\rho$. If $S$ uses
the group set $B$, the unique maximizing family of distributions
gives the colour of $S$ in group $j$ the mass
\begin{equation}\label{opt}
                         \frac{y_{B-j}}{u_B}.
\end{equation}
There exists a finite selector attaining the value if and only if
$\rho$ is an integer.
\end{theorem}

Give each face $I$ with label set $A$ the entry $w_I=y_A$. An
offer with labels $B$ has face entries summing to $u_B$. For every
$j\notin A$ there are $n_j$ ways to extend $I$ by a colour from
group $j$. Hence
\[
           (Qw)_I=\sum_{j\notin A} n_j u_{A+j}
                    =(My)_A=\rho y_A .
\]
Since $w$ is positive, $\rho=\rho(Q)$. Theorem~\ref{upper} gives
the upper bound and forces~\eqref{opt} if equality holds.

It remains to check the means in Theorem~\ref{criterion}. Fix a
face with labels $A$ and an offer with labels $B$. If $A\subset B$,
only the single label in $B\setminus A$ contributes to the mean,
and its contribution is one. If $B$ omits some labels of $A$,
several terms contribute. The next inequality shows that their sum
is large enough.

\subsection{An inequality from two matchings}

\begin{lemma}\label{exchange}
The vectors $y$ and $u$ in~\eqref{maps} with $My=\rho y$ and $y>0$
satisfy, for every $A,B$,
\begin{equation}\label{switch}
                y_A u_B\ \le\
                \sum_{j\in B\setminus A} y_{B-j}u_{A+j}.
\end{equation}
\end{lemma}

\begin{proof}
We first replace $y$ by $z=M^k\one$ and $u$ by $h=Lz$, where
$\one$ is the all-ones vector. We shall count pairs of matchings
of total weight $z_A h_B$ up to a common factor. In each pair a
path will tell us which $j\in B\setminus A$ to use on the right
of~\eqref{switch}. We then let $k$ tend to infinity.

A \emph{matching} is a set of edges with disjoint endpoints. It
covers the vertices at those endpoints, and its weight is the
product of its edge weights. Use a bipartite graph, with each edge
joining a left vertex to a right vertex and carrying a positive
weight. Require a matching to cover every left vertex and certain
specified right vertices. The other $t$ right vertices are optional.
Call them \emph{terminals} and label them $1,\ldots,t$.

For the moment write $z_A$ for the total weight of the matchings
that cover all required vertices and exactly the terminals in $A$.
Initially take $a-1$ left vertices and just the $t$ terminals on
the right. Join each left vertex to every terminal with weight
one. For any given $A$ a matching amounts to a bijection from the
left vertices to $A$, so $z_A=(a-1)!$.

\emph{Realizing $L$.}
Add one required left vertex $v$ and join it to every terminal
with weight one. To cover exactly the terminals in $B$ we must
match $v$ to some $j\in B$ and cover $B-j$ in the old graph.
The new total weight is therefore $h_B=\sum_{j\in B}z_{B-j}=(Lz)_B$.

\emph{Choosing the label to exchange.}
Take a red matching counted by $z_A$ and a blue one counted by $h_B$.
View them together in the larger graph, with $v$ unused in red.
Set aside the edges common to both matchings. At any vertex with
two remaining edges, one is red and the other blue. Starting at
$v$ we can thus follow a unique path whose edges alternate in
colour (Figure~\ref{fig:switch}).

Every other left vertex and every required right vertex has degree
zero or two in the remaining graph. The path must end at a terminal
$j$. Since it runs from left to right it has odd length. Its first
edge is blue, so its last edge is also blue. Thus $j$ is covered
only in blue and belongs to $B\setminus A$.

Switch the two colours along the path, leaving the common edges in
both matchings. The red matching gains $v$ and $j$ and is counted
by $h_{A+j}$. The blue matching loses both endpoints and is counted
by $z_{B-j}$. The product of the weights is unchanged. From the
resulting pair we recover the same path by starting at $v$, so the
switch is injective. Summing over all original pairs gives
\[
             z_A h_B\le\sum_{j\in B\setminus A}z_{B-j}h_{A+j}.
\]

\begin{figure}[ht]
\centering
\begin{tikzpicture}[every node/.style={font=\small},
   l/.style={draw=ink,rectangle,minimum size=6mm,fill=white,inner sep=0pt},
   t/.style={draw=ink,circle,minimum size=6mm,fill=white,inner sep=0pt}]
\foreach \shift/\pass in {0/0,6.6/1}{
\begin{scope}[xshift=\shift cm]
\coordinate (v) at (0,0);
\coordinate (a) at (.8,1.25);
\coordinate (b) at (1.6,0);
\coordinate (c) at (2.4,1.25);
\coordinate (d) at (3.2,0);
\coordinate (j) at (4,1.25);
\ifnum\pass=0
\draw[ink,very thick] (v)--(a) (b)--(c) (d)--(j);
\draw[rust,very thick,densely dashed] (a)--(b) (c)--(d);
\node at (2,-.65) {Before the switch};
\else
\draw[rust,very thick,densely dashed] (v)--(a) (b)--(c) (d)--(j);
\draw[ink,very thick] (a)--(b) (c)--(d);
\node at (2,-.65) {After the switch};
\fi
\node[l] at (v) {$v$};
\foreach \q in {b,d} \node[l] at (\q) {};
\foreach \q in {a,c} \node[t] at (\q) {};
\node[t] at (j) {$j$};
\end{scope}}
\end{tikzpicture}
\caption{Squares are left vertices and circles are right vertices.
The blue matching uses solid edges and the red matching uses dashed
edges. Switching the path transfers $v$ and $j$ to red. Both
matchings still cover every internal vertex of the path.}
\label{fig:switch}
\end{figure}

The switch in Figure~\ref{fig:switch} also follows from a more
general result. Attach an external edge
at $v$ and at each terminal, to be used exactly when the internal
matching leaves that vertex free. This is a \emph{matchings circuit}
in McQuillan's terminology. The weight for leaving a vertex
uncovered, called its \emph{fugacity}, is zero at every vertex.
Thus each vertex must be covered internally or externally.
McQuillan~\cite[Definition~2 and Lemma~28]{mcq} proves that the
weighted counts have the following property, called \emph{windability}. For two choices of external
edges, the product of the two counts decomposes into nonnegative
terms indexed by partitions of the differing choices into singletons
and pairs. Interchanging the choices in any one part preserves its
term. Here, in any nonzero term, the part containing $v$ must pair
it with a terminal in $B\setminus A$. Indeed, gaining one internally
covered left vertex requires gaining one internally covered right
vertex. The path above exhibits that pair directly.

\emph{Realizing $D$.}
To repeat the argument we need a graph whose matchings again cover
exactly $a-1$ optional terminals. In the graph for $h$, make all
the old terminals required. On the right add new optional terminals
$i'$ for $i\in[t]$ and one required vertex $d$. For each $i$ add a
required left vertex $s_i$ joined to $i,i',d$ by edges of weights
$1,1,n_i$, respectively (Figure~\ref{gadget}).

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[scale=.96,every node/.style={font=\small},
  pt/.style={circle,draw=ink,fill=white,minimum size=5mm,inner sep=0pt},
  sq/.style={rectangle,draw=ink,fill=white,minimum size=5mm,inner sep=0pt}]
\foreach \x/\i/\tag in {0/1/1,3/2/2,6/3/3}{
 \node[sq] (l\i) at (\x,0) {$s_{\tag}$};
 \node[pt] (o\i) at (\x-.65,1.05) {$\tag$};
 \node[pt,draw=sea] (f\i) at (\x+.65,1.05) {$\tag'$};
 \draw[ink] (l\i)--(o\i) (l\i)--(f\i);
}
\node[pt,fill=rust!8,draw=rust] (d) at (3,-1.25) {$d$};
\foreach \i in {1,2,3}{
 \draw[rust,thick] (l\i)--node[midway,fill=white,inner sep=1.3pt] {$n_{\i}$} (d);
}
\node[anchor=west,align=left,text=ink] at (7.2,.8) {Old terminals required\\Primed terminals optional};
\node[anchor=west,align=left,text=ink] at (7.2,-.7) {One common required\\right vertex $d$};
\end{tikzpicture}
\caption{The edges added to realize $D$ for three groups. Each new
left vertex $s_i$ can cover the old terminal $i$, the new terminal
$i'$ or the common vertex $d$. The edge to $d$ has weight $n_i$.
The other two have weight one. The old graph is omitted.}
\label{gadget}
\end{figure}

Restrict a matching to the old graph. If it leaves $i$ free, then
$s_i$ must cover $i$, since no other new vertex can do so. Of the
remaining $s_i$, exactly one, say $s_j$, covers $d$. All the others
cover their primed terminals. Thus the new matching covers precisely
the primed terminals indexed by $A$ if the old one covers $A+j$
and $s_j$ covers $d$, for some $j\notin A$. Each such old matching
extends uniquely for this $j$ and its weight is multiplied by $n_j$.
The new entry at $A$ is therefore $\sum_{j\notin A}n_jh_{A+j}$.
This realizes $Dh=Mz$.

\emph{Passing to the eigenvector.}
Alternating the two constructions gives the inequality at every
$k\ge0$ for $z=M^k\one$ and $h=Lz$. The initial factor $(a-1)!$
occurs twice on both sides and cancels. Since a power of $M$ is
positive, Perron--Frobenius gives $\rho^{-k}M^k\one\to c y$ for
some $c>0$. By linearity, $\rho^{-k}h\to c u$. Divide the inequality
by $\rho^{2k}$, take limits and cancel $c^2$ to obtain~\eqref{switch}.
\end{proof}

\subsection{Checking every mixture}

\begin{proof}[Completion of the proof of Theorem~\ref{groups}]
Fix a face $I$ with labels $A$. A colour $i$ in group $j$ extends
$I$ exactly when $j\notin A$. By~\eqref{weight} and~\eqref{opt}
its weight is
\[
 c^I_i=\begin{cases}
       0 & j\in A,\\
       u_{A+j}/y_A & j\notin A.
     \end{cases}
\]
The total weight is $\sum_{j\notin A}n_j u_{A+j}/y_A=\rho$.
For an offer $S$ with labels $B$, the mean weight is
\[
              \sum_i c^I_i p_S(i)
         =\frac{\sum_{j\in B\setminus A}y_{B-j}u_{A+j}}{y_Au_B}
         \ \ge\ 1
\]
by Lemma~\ref{exchange}. This proves every test in
Theorem~\ref{criterion}.

Here one can also see directly why repeated group labels in a
deletion cause no difficulty. Extend the distinct labels of the
deleted colours to any $(a-1)$-set $A$. The weights above vanish
on every deleted colour and have mean at least one on every
mixture. Thus some undeleted colour has mass at least $1/\rho$.
We obtain $V=1/\rho$, uniqueness from Theorem~\ref{upper} and the
criterion for finite attainment from Corollary~\ref{integral}.
\end{proof}

\begin{corollary}[Pair offers]\label{pairclass}
For a connected graph of allowed pairs, the spectral bound is exact
if and only if the graph is complete multipartite.
\end{corollary}

\begin{proof}
Suppose the bound is exact. For each colour $i$ its neighbours
$E(\{i\})$ meet every edge. Hence two colours both nonadjacent to
$i$ cannot be adjacent to one another. The relation of being equal
or nonadjacent is therefore transitive. It is reflexive and symmetric
as well. Its classes are the required groups, with all pairs allowed
between different groups and none within a group. Conversely, for
any such partition Theorem~\ref{groups} gives equality.
\end{proof}

Even a path on four colours gives a strict bound. Neither endpoint
of its last edge is adjacent to its first vertex.

\section{Examples and the role of memory}\label{examples}

\subsection{One forbidden pair and a larger family}

Return to the four colours of Figure~\ref{pairsfig}, with
$\{3,4\}$ forbidden. To see how the size of the last group enters
the answer, keep the singleton groups $\{1\}$ and $\{2\}$ and
allow the third group to have any size $m\ge1$. The forbidden
pairs are precisely those within this group. With $a=2$ the rows
of $M$ are indexed by single group labels, and~\eqref{maps} gives
\[
 M=\begin{pmatrix}
      m+1&1&m\\ 1&m+1&m\\ 1&1&2
    \end{pmatrix}.
\]
Interchanging the singletons fixes the normalized positive
eigenvector, so it has the form $(x,x,z)$. On vectors of this
form the first and third coordinates of the image are
\[
 \begin{pmatrix}m+2&m\\2&2\end{pmatrix}
 \begin{pmatrix}x\\ z\end{pmatrix}.
 \qquad\text{Thus}\qquad
 \rho=\frac{m+4+\sqrt{m^2+8m}}2 .
\]
For $m\ge2$ the root $\rho$ is irrational. Otherwise the square
root would be an integer $k\ge0$ and
$(m+4-k)(m+4+k)=16$. The factors are positive and have the same
parity. The only possibilities, $(2,8)$ and $(4,4)$, give $m=1$
and $m=0$, respectively. By Theorem~\ref{groups}, no finite
selector attains the value for $m\ge2$.

For $m=2$ we get $\rho=3+\sqrt5$ and can take
$y=(1,1,\alpha)$, where $\alpha=(\sqrt5-1)/2$. Formula~\eqref{opt}
splits $\{1,2\}$ equally. On a \emph{mixed pair}, consisting of
one singleton and one member of $\{3,4\}$, it gives the latter
the share $1/(1+\alpha)=\alpha$.

Why this particular share? Keep the equal split on $\{1,2\}$,
but give the member of $\{3,4\}$ a fraction $r\in(0,1)$ on every
mixed pair. There are two kinds of deletion, and they pull $r$
in opposite directions. We claim that
\[
            F(p)=\min\left\{\frac{r}{2+2r},\ \frac{1-r}{2}\right\}.
\]

Delete $1$ and give $2,3,4$ weights $2,1/r,1/r$, respectively.
Every pair containing $1$ has mean weight one, and a mixed pair
containing $2$ has mean $2(1-r)+1$. Thus every mixture has mean
at least one. Dividing by the total weight $2+2/r$ gives the first
lower bound on the largest remaining coordinate.

Delete $3$ instead. Give $1$ and $2$ weight $1/(1-r)$ each and
$4$ weight zero. Every mixed pair has mean one and $\{1,2\}$ has
mean $1/(1-r)$. This gives the second bound. In both calculations
the deleted colour has weight zero. Mixing the pairs through that
colour as in Theorem~\ref{upper} makes the corresponding bound
exact. The other two deletions follow by symmetry.

The first bound increases with $r$ and the second decreases.
They agree when $r^2+r=1$, that is, at $r=\alpha$
(Figure~\ref{fig:tradeoff}). Theorem~\ref{groups} shows that even
if we let the split vary from pair to pair we cannot do better.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=10cm,y=7cm,every node/.style={font=\small}]
\foreach \y in {.1,.2,.3,.4,.5}{
  \draw[ink!15] (0,\y)--(1,\y);
  \node[anchor=east] at (0,\y) {$0\y$};}
\draw[ink!70,->] (0,0)--(1.06,0) node[right] {$r$};
\draw[ink!70,->] (0,0)--(0,.55);
\foreach \x/\t in {0/0,.25/{1/4},.5/{1/2},.75/{3/4},1/1}{
  \draw[ink] (\x,0)--(\x,-.009) node[below] {$\t$};}
\draw[ink,densely dotted,thick] (.618034,.190983)--(.618034,0)
  node[below] {$\alpha$};
\draw[sea,dashed,thick,domain=.618034:1,samples=50] plot (\x,{\x/(2+2*\x)});
\draw[rust,dashed,thick] (0,.5)--(.618034,.190983);
\draw[sea,line width=1.6pt,domain=0:.618034,samples=80] plot (\x,{\x/(2+2*\x)});
\draw[rust,line width=1.6pt] (.618034,.190983)--(1,0);
\node[anchor=west,text=sea] at (1,.25) {$\dfrac{r}{2+2r}$};
\node[anchor=west,text=rust] at (.18,.46) {$\dfrac{1-r}{2}$};
\draw[ink] (.618034,.19)--(.7,.34) node[above] {Best share $\dfrac{1}{3+\sqrt5}$};
\fill[ink] (.618034,.190983) circle[radius=2.2pt];
\end{tikzpicture}
\caption{On each mixed pair, $r$ is the share given to the member
of $\{3,4\}$. Deleting a singleton gives the rising curve and
deleting $3$ or $4$ gives the falling line. The solid portions
trace $F(p)$, with maximum at $\alpha=(\sqrt5-1)/2$.}
\label{fig:tradeoff}
\end{figure}

For a finite rule, alternate on $\{1,2\}$ and keep a separate
list of length thirteen for each mixed pair. Put the member of
$\{3,4\}$ on its list eight times and its partner five times.
For $r=8/13$ the bounds are $4/21$ and $5/26$. The rule therefore
guarantees $4/21$, within $0.00051$ of the value.

\Needspace{13\baselineskip}
\subsection{Unequal groups with an exact finite rule}

Unequal sizes can also give an integer eigenvalue. Take triples
from five groups of sizes $1,1,1,1,3$. Denote the last group and
its label by $G$. For a pair $A$ of labels put $y_A=2$ if $A$
omits $G$ and $y_A=1$ if $A$ contains $G$. The three terms in
$u_B$ sum to $6$ for three singletons and to $2+1+1=4$ when $B$
contains $G$. In the first case below, $A$ has two singleton
extensions and three extensions from $G$. In the second it has
three singleton extensions. Thus~\eqref{maps} gives
\[
 (My)_A=\begin{cases}
      2\cdot6+3\cdot4=24 & G\notin A,\\
      3\cdot4=12 & G\in A .
 \end{cases}
\]
We have $My=12y$, so $V=1/12$ by Theorem~\ref{groups}. For distinct
singleton colours $b,c,d$ and a colour $e$ in $G$, the proportions
in~\eqref{opt} give the following lists.
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Offer & Proportions in the displayed order & Repeated list\\
\midrule
$\{b,c,d\}$ & $1/3,\ 1/3,\ 1/3$ & $b,c,d$\\
$\{b,c,e\}$ & $1/4,\ 1/4,\ 1/2$ & $b,c,e,e$\\
\bottomrule
\end{tabular}
\end{center}
Use a separate counter for each actual triple. For instance,
replacing $e$ by a different member of $G$ changes the list even
though the group labels stay the same.

Suppose we delete two colours from $G$. No offer contains both.
To see the guarantee directly, take $A$ to consist of $G$ and one
singleton label. Give the other three singletons weight $4$ each
and every other colour weight zero. Each offer contains at least
one of the three, with share at least $1/4$. The mean weight is
therefore at least one, the total weight is $12$, and both deleted
colours have weight zero.

\Needspace{9\baselineskip}
\subsection{Two cases with short rules}\label{short}

\paragraph{Equal groups.}
If all $t$ groups have size $d$, then row $A$ of $M$ counts
$t-a+1$ choices of a new label, $d$ colours with that label and
$a$ choices of a label to remove. All row sums equal $ad(t-a+1)$.
The all-ones vector is positive, so $V=1/[ad(t-a+1)]$. For $d=1$
all $a$-subsets of the $N$ colours are allowed and the value is
$1/[a(N-a+1)]$. In particular we recover $1/6$ for the left-hand
game in Figure~\ref{pairsfig}.

Keep the groups chosen in the last $a-1$ rounds in a queue, in
order of choice. Start with the queue empty. Choose an offered
colour whose group is absent from the queue, breaking ties in a
fixed order. There is always such a group, since the
offer has $a$ distinct labels. Append the chosen group and drop
the oldest entry if the queue now has length $a$.

Successive choices from one group are at least $a$ rounds apart.
Take a subsequence on which all colour frequencies converge and
sum the limits within groups. Each group has limiting share at
most $1/a$. Removing the $a-1$ largest group shares leaves at
least $1/a$ on $t-a+1$ groups. Thus the $a$th largest group share
is at least $1/[a(t-a+1)]$. In each of the first $a$ groups at
least one colour has at least $1/d$ of its group's share. The
upper frequencies of these colours are at least $V$.

\paragraph{One colour from every group.}
When $t=a$, put $y_{[t]-i}=n_i$. Then $u_{[t]}=N$ and
$(My)_{[t]-i}=n_i N$, so $V=1/N$. This includes the case of
$a-1$ fixed colours and one freely varying colour. With five
colours and triples, for example, the value is $1/5$, compared
with $1/9$ when all triples are allowed.

For the lower bound we need only that every offer meets every
group. Repeat a word of length $N$ containing $n_i$ copies of
label $i$. In each round choose an offered member of the group
whose turn it is. Along any subsequence on which all colour
frequencies converge, the limiting share of group $i$ is $n_i/N$.
One of its $n_i$ colours must then have upper frequency at least
$1/N$. This works even if some of the grouped offers are missing.

\subsection{Unrestricted memory}

The short rules above keep several colours frequent at once along
a single subsequence. With the full history we can instead arrange
for different colours to dominate different prefixes.

\begin{proposition}\label{history}
If each offer has size at least $a$ and contains the current colour,
one strategy using the full history gives at least $a$ colours upper
frequency one.
\end{proposition}

\begin{proof}
Give every colour timestamp zero. If $t$ rounds have elapsed at
the start of phase $j\ge1$, hold the current colour for $j(t+1)$
rounds. At the end of these holds its share is at least
\[
                \frac{j(t+1)}{t+j(t+1)}\ge\frac{j}{j+1}.
\]
Give this colour timestamp $j$. In the next round choose an offered
colour of smallest timestamp, breaking ties in a fixed order. That
colour starts the next phase.

Call a colour recurrent if it starts infinitely many phases. Since
$U$ is finite, there is a phase after which only recurrent colours
start phases. All other timestamps are then fixed. If fewer than
$a$ colours were recurrent, wait until each of them has a timestamp
larger than all the fixed ones. Every offer would include a colour
with a fixed timestamp, forcing one of them to start the next phase,
a contradiction. Each recurrent colour thus has upper frequency one,
as witnessed by the prefixes ending with its own blocks of holds.
\end{proof}

\section{Spanning trees as colours}\label{trees}

Take a finite connected graph without loops. Parallel edges, those
joining the same two vertices, are distinct. Use the graph's $N$
\emph{spanning trees} as colours. Each is a connected subgraph
containing every vertex and no cycle.
The presenter restricts the selector's choice by blocking edges.
Which sets of trees can the presenter offer?

The supplied position consists of a tree and $q$ labelled
\emph{blockers} on distinct edges outside it. An edge with no
blocker is \emph{free}. Each round the presenter moves all blockers
simultaneously to distinct off-tree edges. Each must change edges
and land on an edge sharing an endpoint with its source. Blockers
may use edges vacated in the same round.

After seeing the destinations the selector either holds or inserts
a free off-tree edge. This edge and the tree path between its ends
form a unique cycle. To complete the change, delete an old tree
edge on that cycle. We record the resulting tree, including on a
hold. If no blocker motion is possible, play ends. Frequency
conditions apply only to infinite plays.

\paragraph{Parallel edges.}
Join two vertices by $N\ge4$ parallel edges and put $q=N-2$.
Each tree is a single edge. After a motion the replies are the
current edge and the unique free off-tree edge.

To offer any desired pair containing the current tree, target the
remaining $q$ edges. Each blocker can reach at least $q-1\ge1$
targets, and any two together can reach all $q$. Thus each set of
blockers can reach at least as many targets as it has members.
Hall's marriage theorem gives an assignment of distinct legal
destinations.

Fix one such assignment for each placement and desired pair.
A finite selector in the pair game can simulate a finite selector
that reads labels by storing and updating the placement. Conversely,
a selector in the graph game can ignore the labels and read off
the pair. This gives the game with all pairs allowed, as in the
project notes~\cite{damp09}. By Section~\ref{short} the value for
two frequent trees is $1/[2(N-1)]$.

\paragraph{Simple graphs.}
Suppose no two edges have the same endpoints. Each free off-tree
edge $e$ creates a cycle $C_e$ of length at least three. We may
delete any of its $|C_e|-1$ old edges. Each new tree identifies
the exchange, so including the hold there are
$1+\sum_e(|C_e|-1)$ replies, summed over free off-tree edges.

If at least two edges lie outside the current tree, pick any two.
They form no cycle, so we can extend them to a spanning tree by
joining components. Reaching that tree takes at least two insertions.
Counting replies therefore cannot justify allowing every subset of
that size containing the current tree.

\subsection{The complete graph on four vertices}

Take the graph $K_4$ with an edge $ij$ between each pair of distinct
vertices $i,j\in\{1,2,3,4\}$. Use two blockers and ask for three
frequent trees. Call the blockers \emph{adjacent} if their edges
share a vertex. From a supplied start with adjacent blockers, let
$V_4$ be the supremum over finite selectors of the infimum of the
third largest upper frequency on infinite plays.

A tree on four vertices is either a \emph{star}, with all three
edges incident to one vertex, or a path. There are four choices
of a star centre and $4!/2=12$ paths, since reversing a path gives
the same tree. A \emph{leaf} is a vertex incident to just one tree
edge. For $i\ne j$ let $T_{ij}$ consist of the trees in which $i$
is a leaf attached to $j$. There are three such trees, one for
each tree on the remaining three vertices.

\Needspace{10\baselineskip}
\begin{proposition}\label{kfour}
Disjoint blockers have no legal move. From any adjacent start,
$V_4$ equals the finite-memory value for the twelve offers $T_{ij}$.
There is an eight-state selector with worst score exactly $1/16$.
For the game as a whole,
\[
              \frac1{16}\ \le\ V_4\
               \le\ \frac{2}{(\sqrt5+\sqrt2+1)^2}.
\]
\end{proposition}

\Needspace{6\baselineskip}
\begin{proof}
\emph{Which triples occur?}
Of the three off-tree edges, two are occupied. If these are
disjoint, both blockers would have to move to the third edge,
which is impossible. After a legal motion the free off-tree edge
creates a triangle or a four-cycle when inserted
(Figure~\ref{fig:trees}). In the latter case the blockers occupy
the disjoint diagonals. They stay disjoint after every reply, so
only the triangle case occurs on infinite plays.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[every node/.style={font=\small},
  pt/.style={circle,minimum size=5.4mm,inner sep=0pt,fill=white,draw=ink},
  freeedge/.style={sea,dashed,line width=1.3pt},
  blocked/.style={rust,densely dotted,line width=1.3pt}]
\foreach \dx/\k in {0/0,6.5/1}{
\begin{scope}[xshift=\dx cm]
\coordinate (a) at (0,1.9);
\coordinate (b) at (2.4,1.9);
\coordinate (c) at (2.4,0);
\coordinate (d) at (0,0);
\draw[ink,very thick] (a)--(b)--(c)--(d);
\ifnum\k=0
\draw[blocked] (a)--(c) (a)--(d);
\draw[freeedge] (b)--(d);
\node at (1.2,-.68) {Free edge $24$ gives $T_{12}$};
\else
\draw[blocked] (a)--(c) (b)--(d);
\draw[freeedge] (a)--(d);
\node at (1.2,-.68) {Free edge $14$ ends play after the reply};
\fi
\foreach \q/\v in {a/1,b/2,c/3,d/4} \node[pt] at (\q) {$\v$};
\end{scope}}
\end{tikzpicture}
\caption{The solid edges form the current tree. Dotted edges carry
blockers and the dashed edge is free. On the left the selector can hold
or insert $24$ and delete $23$ or $34$. All three replies keep
$1$ attached to $2$. On the right the occupied edges are disjoint,
so play ends after the reply.}
\label{fig:trees}
\end{figure}

In the triangle case the fourth vertex $i$ is attached to a vertex
$j$ of the triangle by a single edge $ij$. All replies keep this
edge. The hold and the two changes give exactly the three trees of
$T_{ij}$. The blockers occupy the other two edges incident to $i$.

Conversely, given $T_{ij}$ containing the current tree, target
the other two edges at $i$. The current and desired pairs are
adjacent pairs among the same three off-tree edges. For identical
pairs, swap the blockers. Otherwise move the blocker on the common
edge to the new edge and the other to the common edge. These moves
use adjacency in the desired and current pairs, respectively.
After any reply the blockers remain adjacent.

These motions let a selector for triples simulate the labelled
placements as in the parallel-edge case. Conversely, every motion
on an infinite play specifies a legal triple. The values therefore
agree. The family is connected, since each path lies in two triples,
one per leaf, containing the stars centred at its inner vertices.
Any two vertices can be the inner vertices of a path.

\emph{An eight-state rule.}
Split the edges into the three pairs of opposite (disjoint) edges
and give the pairs weights $0,1,2$. The \emph{class} of a tree
is its weight sum modulo three. Every star uses each weight once,
so has class zero. A path uses opposite edges of weight $i$ and
a middle edge of weight $j\ne i$. Its class is $2i+j\equiv j-i$
modulo three. Each ordered pair of distinct weights gives two
choices of middle edge, so the class sizes are $4,6,6$.

Each triangle uses three distinct weights. Its replies omit
different edges of the triangle, so they belong to different
classes. Repeat the requests
\[
                        0,0,1,1,1,2,2,2 .
\]
Choose the unique reply in the requested class. On a four-cycle
hold. The eight positions in the word are the memory states.
On infinite plays the class shares are $2/8,3/8,3/8$. Dividing by
the class sizes gives $1/16$ in each case, so one tree per class
has upper frequency at least $1/16$ by Section~\ref{short}.

\emph{Sharpness for this rule.}
Repeating any triple gives its star share $2/8$ and each path
$3/8$, whatever the starting position in the word. A star belongs
to three triples and a path to two. The uniform mixture over the
twelve triples therefore gives every tree the same mass, since
\[
                 \frac{3}{12}\frac28
                 =\frac{2}{12}\frac38=\frac1{16}.
\]
The positive guarantee excludes any reachable bottom strongly
connected component missing a tree. The tour in the proof of Theorem~\ref{character}
thus realizes the mixture on a convergent play, which we can
simulate from any adjacent start.

\Needspace{9\baselineskip}
\emph{An upper bound for all finite rules.}
Consider the four offers $T_{12},T_{13},T_{14},T_{21}$. Their stars
have distinct centres. A path cannot belong to two of the offers,
since its two leaf edges are disjoint and all four specified
attachments use vertex $1$. Thus the four offers are pairwise
disjoint.

Fix any family $p$. Within each of the four offers write the masses
in decreasing order $x\ge y\ge z$, with the letters local to that
offer. We may assume $z>0$ in each case, since otherwise $F(p)=0$.
After a deletion of two trees let $r$ be the largest remaining mass
in an offer and let $H$ be the sum of the four reciprocals $1/r$.
Give each offer coefficient $1/(Hr)$. By disjointness an undeleted
tree receives mass from at most one offer, hence at most $1/H$.

We want a deletion making $H$ large. With probability $1/2$ choose
one of the four offers uniformly and delete its two largest entries.
With the remaining probability choose two distinct offers uniformly
and delete the largest entry in each. Break ties in a fixed order.
For a given offer the probability of losing two entries is
$(1/2)(1/4)=1/8$, and the probability of losing just the largest
is $(1/2)(2/4)=2/8$. With probability $5/8$ it loses neither.
Its expected contribution to $H$ is therefore
\[
      \frac18\left(\frac5x+\frac2y+\frac1z\right)
      \ \ge\ \frac{(\sqrt5+\sqrt2+1)^2}{8}
\]
by Cauchy--Schwarz and $x+y+z=1$. Summing over the four offers,
we find that some deletion has $H\ge(\sqrt5+\sqrt2+1)^2/2$.
Use this deletion and the mixture just constructed. Equation~\eqref{delete}
gives $F(p)\le1/H$, and maximizing over $p$ as in
Theorem~\ref{character} proves the upper bound.
\end{proof}

\paragraph{Open questions.}
Can another finite rule on $K_4$ guarantee more than $1/16$?
For general offers, when the spectral bound is exact,
Corollary~\ref{integral} shows that a rational value can be attained
with finite memory. When the bound is strict, does a rational value
still imply the existence of a rational maximizing family?

\clearpage
\bibliographystyle{plain}
\bibliography{references}

@inproceedings{cdhr,
  author = {Krishnendu Chatterjee and Laurent Doyen and Thomas A. Henzinger and Jean-Fran{\c c}ois Raskin},
  title = {Generalized Mean-payoff and Energy Games},
  booktitle = {IARCS Annual Conference on Foundations of Software Technology and Theoretical Computer Science},
  publisher = {Schloss Dagstuhl}, series = {LIPIcs}, volume = {8},
  pages = {505--516}, year = {2010},
  doi={10.4230/LIPIcs.FSTTCS.2010.505},
  note={\href{https://doi.org/10.4230/LIPIcs.FSTTCS.2010.505}{10.4230/LIPIcs.FSTTCS.2010.505}}
}

@misc{damp08,
  author = {{DAMP project notes}},
  title = {{DAMP08}: Strict Finite Synthesis, Count Profiles and the Three-colour Obstruction},
  year = {2026},
  note = {Unpublished project notes}
}

@misc{damp09,
  author = {{DAMP project notes}},
  title = {{DAMP09}: Finite Memory in Frequency Games: Strict Synthesis and a Sharp Parallel-edge Obstruction},
  year = {2026},
  note = {Unpublished project notes, 3 October 2026}
}

@inproceedings{fairness,
  author = {Alessandro Bianco and Marco Faella and Fabio Mogavero and Aniello Murano},
  title = {Quantitative Fairness Games},
  booktitle = {Proceedings of the 8th Workshop on Quantitative Aspects of Programming Languages ({QAPL} 2010)},
  series = {Electronic Proceedings in Theoretical Computer Science},
  volume = {28},
  pages = {48--63},
  year = {2010},
  doi={10.4204/EPTCS.28.4},
  note={\href{https://doi.org/10.4204/EPTCS.28.4}{10.4204/EPTCS.28.4}},
  url = {https://arxiv.org/pdf/1006.5097}
}

@inproceedings{velner,
  author = {Yaron Velner},
  title = {Finite-Memory Strategy Synthesis for Robust Multidimensional Mean-Payoff Objectives},
  booktitle = {Joint Meeting of the 23rd EACSL Annual Conference on Computer Science Logic and the 29th Annual ACM/IEEE Symposium on Logic in Computer Science ({CSL--LICS} 2014)},
  year = {2014}, pages={79:1--79:10}, publisher={ACM},
  doi={10.1145/2603088.2603096},
  note={\href{https://doi.org/10.1145/2603088.2603096}{10.1145/2603088.2603096}.
    Full version, \href{https://arxiv.org/abs/1209.1007v2}{arXiv:1209.1007v2}}
}

@article{lehrer,
  author = {Ehud Lehrer and Eilon Solan},
  title = {Approachability with bounded memory},
  journal = {Games and Economic Behavior},
  volume = {66},
  number = {2},
  pages = {995--1004},
  year = {2009},
  doi={10.1016/j.geb.2007.07.011},
  note={\href{https://doi.org/10.1016/j.geb.2007.07.011}{10.1016/j.geb.2007.07.011}}
}

@article{fan,
  author = {Yi-Zheng Fan and Hui-Feng Wu and Yi Wang},
  title = {The largest {Laplacian} eigenvalue and the balancedness of simplicial complexes},
  journal = {Journal of Algebraic Combinatorics}, volume={61}, number={4},
  pages={Article 53}, year={2025},
  doi={10.1007/s10801-025-01419-1},
  note={\href{https://doi.org/10.1007/s10801-025-01419-1}{10.1007/s10801-025-01419-1}.
  Preprint, \href{https://arxiv.org/abs/2405.19078}{arXiv:2405.19078}}
}

@misc{mcq,
  author = {Colin McQuillan},
  title = {Approximating {Holant} problems by winding},
  year = {2013},
  note = {\href{https://arxiv.org/abs/1301.2880}{arXiv:1301.2880}}
}

@book{oxley,
  author={James Oxley}, title={Matroid Theory},
  edition={Second}, publisher={Oxford University Press}, year={2011},
  doi={10.1093/acprof:oso/9780198566946.001.0001},
  note={\href{https://doi.org/10.1093/acprof:oso/9780198566946.001.0001}{Publisher's edition}}
}
\end{document}